\documentclass[11pt,reqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,pdfauthor={Nazeeh Abdul-Hadi},
 pdftitle={Transversal groups of a qutrit in seven qubits}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\vecop}{vec}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\HH}{\mathcal H}
\newcommand{\CC}{\mathcal C}
\newcommand{\GG}{\mathcal G}
\newcommand{\PP}{\mathcal P}
\newcommand{\one}{\mathbf 1}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\left\|#1\right\|}
\title[Transversal groups on seven qubits]{Transversal groups of a qutrit\\ in seven qubits}
\author{Nazeeh Abdul-Hadi}
\date{December 2026}
\begin{document}
\begin{abstract}
Suppose a three-dimensional complex subspace of seven qubits
corrects an arbitrary error on one unknown qubit. We prove that
every product of one-qubit unitaries preserving this subspace
squares to a scalar on the full physical space. In a common choice
of local bases the entire group consists of commuting Pauli
operators up to phase. Its projective logical image has order at
most four, and the physical group modulo phase has order at most
eight. We exclude orders three and four by resolving the logical
eigenspaces of a candidate product and testing two and three copies
of the code projector. For the two cases requiring three copies,
integer certificates use different bounds on the residual
coefficients. No assumption of purity or of a stabilizer construction
is made. The existence of the subspace remains open.
\end{abstract}
\maketitle

\section{The transversal group}
Put $\HH=(\C^2)^{\otimes 7}$. Let $V:\C^3\to\HH$ be an
isometry onto $\CC$ and $P=VV^*$. Write $\PP_j$ for the
phase-free Pauli words of weight $j$, and set
\[
 r_E=\tfrac13\tr(PE),\qquad A_j=\sum_{E\in\PP_j}r_E^2 .
\]
The error-detection conditions for correcting a single unknown
qubit error without assistance~\cite{kl} are
\begin{equation}\label{eq:detect}
 PEP=r_E P,\qquad E\in\PP_1\cup\PP_2 .
\end{equation}
There are $21+189=210$ conditions. By linearity,
\eqref{eq:detect} extends to any operator supported on at most two
sites, with $r_E$ given by the same trace formula. Purity means that all 210 means vanish.
We allow them to be nonzero.

Write $\GG$ for the group of products $U=U_1\otimes\cdots\otimes U_7$
that preserve $\CC$ as a subspace, modulo scalar phases on $\HH$.
Its logical action is the homomorphism to $\mathrm{PU}(3)$ induced
by $U\mapsto V^*UV$. We do not include permutations of the qubits
in $\GG$.

\begin{theorem}\label{thm:orders}
For any solution of~\eqref{eq:detect}, every element of $\GG$
has order one or two.
\end{theorem}

\begin{corollary}\label{cor:group}
There is one choice of local bases in which $\GG$ consists of
commuting Pauli words modulo phase. The group is elementary
abelian of order at most eight. Its projective logical image has
order at most four. In the pure case the action is faithful,
so $|\GG|\le4$.
\end{corollary}

Eastin and Knill~\cite{ek} give a general obstruction to universal
transversal gate sets. Subset sums and finite-order representatives
are central to the analyses of transversal gates in
\cite{zhang,he}. See also the lattice description of
Ehara and Haruna~\cite{eh}. The question here concerns the order
of each physical product itself. Earlier results at the present
parameters~\cite{necessary} allow the orders $1,2,3,4,6$.
The new step is to exclude three and four even when different
eigenvalues occur inside the code.

This problem is listed as the existence of a $((7,3,3))_2$
code~\cite{zoo,commons}. The second parameter is the dimension
of the logical space. The codeword-stabilized exclusion~\cite{cws}
leaves the problem for general subspaces. Restrictions on products
acting by a common phase include the stabilizer bounds of
Qian~\cite{qian} and Zhang and Cui~\cite{zc}, the overlap
estimates in~\cite{prox} and the pure-code exclusion in~\cite{axes}.
These results concern the kernel of the action. Our tests also
treat a product that acts with two or three distinct logical
eigenvalues.

\subsection{Inputs and proof of the corollary}
We use the following established necessary conditions from
\cite{necessary}. We state them to specify the dependence on the
earlier work.
\begin{enumerate}
\item The 66 columns $E V$ with $E$ the identity or a single-site
Pauli are independent. This is the single-error Gram bound
of~\cite[Theorem 4.1]{necessary}, strengthened in~\cite{axes}.
It applies also when degeneracy is initially allowed.
\item The weight enumerators satisfy
\begin{equation}\label{eq:simplex}
              5 A_1 + A_2 + 3 A_3 \le 1 .
\end{equation}
This follows from the identity with the two nonnegative shadow
terms in the section on the obstruction at a stabilizer vector
in~\cite{necessary}.
\item The projective orders lie in $\{1,2,3,4,6\}$. The kernel
has order at most two. Its only possible nonidentity element has
exactly five nonscalar factors. These are the product-unitary and
transversal-order results of~\cite{necessary}, including the
exclusions of six and seven common axes.
\item Every nonidentity element of $\GG$ has at least four
nonscalar factors, by the corollary on product unitaries in the
section on sharp logical measurements in~\cite{necessary}.
\end{enumerate}
We also use the triviality of the kernel for pure
codes~\cite{axes}. The proof of Theorem~\ref{thm:orders} uses
only the first four inputs.

\begin{proof}[Proof of Corollary~\ref{cor:group}]
In a group in which every element squares to the identity,
$gh=(gh)^{-1}=hg$. Choose a physical representative of each
element whose square is the identity. If two such representatives
$A,B$ satisfy $AB=\xi BA$, then $\xi^2=1$ by conjugating twice by
$A$. Restriction to the three-dimensional invariant space and
taking determinants give $\xi^3=1$. Hence $\xi=1$.

Uniqueness of factors in a nonzero simple tensor up to rescaling
implies that each one-site factor squares to a scalar and that
the factors of two products commute up to a scalar at each site.
After phase adjustments a nonscalar factor is a Hermitian
traceless involution, hence a real unit vector dotted with $(X,Y,Z)$.
Two such factors that commute up to phase have parallel or
orthogonal axes, by the Pauli multiplication rule. Each site
therefore needs at most three mutually orthogonal unoriented axes.
One rotation per site takes them to coordinate axes. The resulting
Pauli words commute even before passing to projective classes.

The logical representatives admit a common eigenbasis. Their
diagonal entries are signs, leaving at most four choices modulo a
common sign. Multiplication by the kernel size gives the bound on
$|\GG|$, with the stated improvement under purity.
\end{proof}

We record also what follows when local gates may be combined
with permutations of the sites. For this larger group modulo phase,
the order is at most $576$. Indeed its permutation image has order
dividing $144$ by the five-cycle result in~\cite{necessary}, and
the kernel of the permutation map is $\GG$. If $\GG$ acts
faithfully on the logical space, $4\cdot144$ suffices. Otherwise
the unique nonidentity element of $\GG$ acting by a common phase
is fixed under conjugation by the larger group. Its five-site
support is therefore preserved. The permutation image then has
order dividing both $144$ and $5!\,2!$, hence dividing $48$.
In this case $8\cdot48=384$ suffices.

\section{From a physical product to logical eigenspaces}
\label{sec:cases}
It suffices to exclude elements of orders $p=3$ and $p=4$, since
the square of an element of order six has order three. Put
$\omega=\exp(2\pi\mathrm i/p)$. Diagonalizing each factor,
exchanging its two eigenvectors if necessary, suppressing an overall
phase and ordering the sites gives
\begin{equation}\label{eq:charge}
 U\ket{x}=\omega^{c(x)}\ket{x},\qquad
 c(x)=\sum_{j=1}^7 a_jx_j\bmod p,\qquad
 0\le a_j\le\lfloor p/2\rfloor .
\end{equation}
The ratios of the local eigenvalues are $p$th roots of unity
because two strings differing at one coordinate give such a ratio.
Local changes of basis preserve the operator space on any given
pair. Permutations relabel the pairs. Thus these reductions preserve
\eqref{eq:detect}, without requiring an invariance of the encoder
under either operation.

For a logical eigenbasis write $b$ for the sorted triple of
residues of its eigenvalues, using strings such as $012$ for
$(0,1,2)$. Set $k_c$ equal to the multiplicity of $c$ in $b$.
Since $U$ preserves the code, $P=\sum_c P_c$, where
$P_c$ is an orthogonal projector of rank $k_c$ supported on
\[
                 B_c=\{x:c(x)=c\}.
\]
The triple cannot be constant since the kernel contains no element
of order three or four. Every unit vector in the code has support
of full affine dimension in $\mathbb R^7$. Otherwise a nonzero
linear combination of $I,Z_1,\ldots,Z_7$ annihilates the vector,
contrary to the independence in Section~1.

\subsection{Order three}
Here $m\ge4$ sites have coefficient one, the rest zero.
Set $W=\sum_{j=1}^m x_j$. The distributions on the logical
eigenvectors have common first and second moments $\mu,\nu$
by~\eqref{eq:detect}. If the possible weights in an occupied
sector are $u,v$, then
\begin{equation}\label{eq:twopoints}
                        \nu=(u+v)\mu-uv.
\end{equation}
A single weight would contradict full affine dimension.
Complementing all $m$ bits and inverting the generator exchanges
$c$ with $m-c\bmod 3$.

For $m=4$ only $0,1$ can occur. Their weight pairs $(0,3)$ and
$(1,4)$ force $\mu=2$, $\nu=6$. With $z_i=1-2x_i$ the sum of
the six pair means is $(\E[(4-2W)^2]-4)/2=2$.
The average of $z_i z_j z_k$ over the four triples at weights
$0,1,3,4$ is respectively $1,-1/2,1/2,-1$.
Hence the two sectors have average triple means $2/3,-2/3$.
Their multiplicities are two and one in some order. On $P/3$,
Cauchy--Schwarz gives $A_2\ge 2^2/6$ and
$A_3\ge4(2/9)^2$, contradicting~\eqref{eq:simplex}.

For $m=5$, the simultaneous presence of $0,1$ again forces
$\mu=2$, $\nu=6$. The sum of the five one-site means is one,
and the sum of the ten pair means is two. Thus $5A_1\ge1$ and
$A_2>0$. Complementation excludes $1,2$ as well. Only $002$
remains up to equivalence. At $m=6$ complementation exchanges
$1,2$, giving four triples.

For $m=7$ a double occurrence of $0$ would give a two-plane
supported at weights $0,3,6$. The quadratic
$(W-3)(W-6)/18$ singles out the zero string there. Its compression
is scalar of rank at most one, so both vectors vanish on that
string. Now $(1-x_i)(W-3)/3$ singles out the weight-six string
missing $i$ on the remaining support. The same argument eliminates
each such string. Support at weight three alone is impossible.
Complementation excludes a double occurrence of $1$. We arrive at
\begin{equation}\label{eq:three-list}
\begin{array}{c|l}
m&b\\ \hline
5&002\\
6&001,\ 011,\ 012,\ 112\\
7&012,\ 022
\end{array}
\end{equation}

\subsection{Order four}
Now $r$ entries of $a$ are one, $s$ entries are two, and
$u=7-r-s$ are zero. The square has support $r$, so $4\le r\le7$.
When all three logical residues have the same parity,
the square is in the kernel. In particular we reject such triples
if $r=4$. Complementing all $r$ bits and inverting the generator
allows $c\mapsto r-c$. If $s>0$, complementing one of the $s$
bits allows $c\mapsto c+2$. We keep the lexicographically least
sorted triple under these operations.

We give the finite screening procedure, adapted
from~\cite{necessary}. The identity, seven $Z$'s and the two
off-diagonal matrix units at each site form a basis of the
single-error space. Acting on an eigenvector shifts its residue
by $j$ with multiplicities
\[
                   (h_0,h_1,h_2,h_3)=(8+2u,r,2s,r).
\]
Independence requires $|B_j|\ge\sum_{c\in b} h_{j-c}$, counting
repetitions in $b$. Within a repeated residue delete any string whose
indicator on the current support is a linear combination of
square-free monomials of degree at most two. Its contribution to
the compression is a scalar matrix of rank at most one on a plane.
Continue until the support stabilizes. One may first delete a
whole layer with the same two Hamming weights if its size is less
than $k_c$ and its indicator passes the same test. These operations
preserve permutations within the two types of marked sites and
flips at unused sites. The remaining support has size at least
$k_c h_0$ because the zero-shift errors preserve it. Full affine
dimension also requires variation within each nontrivial group
of equal coefficients and full affine span of the possible weight
pairs, omitting a group of size zero.

Let $L_c$ be the remaining pairs $(i,j)$ of weights in the two
groups. For a subset of $a$ sites from the first and $d$ from the
second, the mean of its diagonal character on this layer is
$F_{ad}(i,j)=K_a(r,i)K_d(s,j)$, where
\[
 K_a(r,i)=\binom{r}{a}^{-1}
       \sum_{\ell=0}^a(-1)^\ell\binom{i}{\ell}\binom{r-i}{a-\ell}.
\]
We use the convention that out-of-range binomial coefficients vanish.
Assign signed masses $p_c(i,j)$ of sum one to each $L_c$.
The quantities $f_{c,ad}=\sum_{L_c}p_c(i,j)F_{ad}(i,j)$ must
be independent of the occupied residue for $a+d\le2$.
Indeed these equalities hold for the actual measurement masses
of $P_c/k_c$ by detection. Put $f_{ad}=\sum_c k_c f_{c,ad}/3$.
Cauchy--Schwarz on each subset type and~\eqref{eq:simplex} give
\begin{equation}\label{eq:minimum}
 \sum_{1\le a+d\le3}\binom ra\binom sd\, w_{a+d}\, f_{ad}^2\le1,
 \qquad (w_1,w_2,w_3)=(5,1,3).
\end{equation}
Allowing signed masses can only lower the minimum. The verifier
\texttt{screen.py} uses rational elimination for the equalities.
It subtracts from one particular image $(f_{ad})$ its orthogonal
projection onto the images of the homogeneous directions, in the
weighted norm in~\eqref{eq:minimum}.

There are 68 representatives before testing the square. In the
order used by the program, nine fail the square test, seven the
error count, three the size test after deletion, 35 the affine
test, seven the moment equalities and three the minimum test.
The three rejected minima are $19/12$, $7/3$ and $31/10$ for
$(r,s,b)=(4,2,001),(4,2,011),(6,1,012)$, respectively.
The remaining four and their minima are
\begin{equation}\label{eq:four-list}
\begin{array}{c|c|c|c}
r&s&b&\text{minimum}\\ \hline
4&3&011&1/15\\
4&3&012&0\\
4&3&013&1/12\\
5&2&012&1/5
\end{array}
\end{equation}
The count by failure type concerns a sequential test. For example,
a case rejected for its square need not meet the other conditions.

\section{Linear identities and two-copy exclusions}\label{sec:cert}
We now work in one fixed case of~\eqref{eq:three-list} or
\eqref{eq:four-list}. Write $P_{xy}$ for a computational basis
entry and reserve a single subscript $P_c$ for a charge projector.
For every operator $E$ supported on at most two sites, including
the identity, we have
\begin{align}
 3PEP-\tr(PE)P &=0,\label{eq:main}\\
 \big(3\tr(P_c E)-k_c\tr(PE)\big)P &=0.\label{eq:color}
\end{align}
For the second equality, compress the first to the $k_c$-dimensional
sector and take the trace there. Here $E$ may be a nondiagonal
matrix unit on its support, extended by the identity. Thus the
equations include transitions between different residues.

\subsection{What is averaged}
All moments below are averages of entries of $P^{\otimes d}$
for a single code at a time, with $d=2$ or $3$. We first average
over independent one-site diagonal phases. For a monomial
\[
               \prod_{\ell=1}^d P_{x_\ell y_\ell}
\]
the result vanishes unless the number of ones among the $x_\ell$
equals that among the $y_\ell$ at each physical site. Fourth
roots of unity suffice for every phase average here and below,
since the exponents lie between $-3$ and $3$. Also
$P_{xy}=0$ unless $c(x)=c(y)$ is occupied. We average over
permutations of the sites with the same coefficient in
\eqref{eq:charge}, over arbitrary bit flips at unused sites and
over complex conjugation. Thus the moments are real. The group
of site permutations and bit flips used here normalizes the
diagonal phases up to scalars. Complex conjugation preserves
each coordinate support and the detection equations.

Each of these transformations takes a putative solution to a
solution in the indicated case. None asserts that the code itself
is invariant. We identify reordered factors of a product, and
transpose of the whole monomial gives its conjugate. Within a
rank-one sector the column indices of the factors in that sector
may also be permuted independently, since each entry there is
$a_x\overline{a_y}$ for a single vector $a$.

\subsection{Nonnegative forms}
For a matrix $P$ write $\psi=\vecop P=\sum_{x,z}P_{xz}\ket{x,z}$
and let $\overline P$ denote entrywise conjugation. We use the positive semidefinite operators
\begin{equation}\label{eq:pairforms}
 P\otimes P,\quad P\otimes\overline P,\quad
 \psi\psi^*,\quad k_c P_c\otimes\overline P_c-\psi_c\psi_c^*,
 \qquad \psi_c=\vecop P_c .
\end{equation}
Indeed $P_c\otimes\overline P_c$ is an orthogonal projection
fixing $\psi_c$, and $\norm{\psi_c}^2=k_c$. For the last test the
vector is supported on $B_c\times B_c$, so the entries may be
read directly from $P$.

For clarity, fix a site mask $S$ of size at most two. View strings
with ones only in $S$ as zero-padded strings. If
$E=\ket i\bra j$ on $S$, then, for $x,z$ arbitrary, the
$(x,z)$ entry of~\eqref{eq:main} is
\begin{equation}\label{eq:row}
       \sum_t \left(3P_{x,i+t}P_{j+t,z}
                  -P_{j+t,i+t}P_{xz}\right)=0 ,
\end{equation}
where the sum is over strings $t$ zero on $S$. In the
$(x,z)$ entry of~\eqref{eq:color} the summand is
\[
             (3\cdot\one_{\{c(i+t)=c\}}-k_c)\,P_{j+t,i+t}P_{xz}.
\]
This also specifies which transpose is used in the trace.

\begin{lemma}\label{lem:pairs}
The cases in the following table are impossible. The last two
columns count the terms in the integer certificate.
\[
\begin{array}{c|c|c|r|r}
\text{order}&\text{active coefficients}&b&
 \text{equalities}&\text{positive forms}\\ \hline
3&1^5&002&45&8\\
3&1^6&001&63&15\\
3&1^6&011&75&46\\
3&1^6&012&120&8\\
3&1^6&112&73&49\\
3&1^7&012&89&31\\ \hline
4&1^4 2^3&011&144&68\\
4&1^4 2^3&012&321&116\\
4&1^5 2^2&012&165&0
\end{array}
\]
Here superscripts denote multiplicities.
\end{lemma}

\begin{proof}
The finite identities are given in \texttt{pairs.json}.
For each row let $D>0$ be the supplied integer. The calculation
starts with $D(\tr P)^2$, adds the listed signed multiples of
\eqref{eq:main} and~\eqref{eq:color} at the specified entries, and
then adds positive integer multiples of $v^*Mv$, with explicit
integer vectors $v$ and $M$ from~\eqref{eq:pairforms}.
The program \texttt{pairs.py} expands the expressions and groups
the products as described above. Every resulting coefficient is
zero. Taking expectations would therefore give
\[
                        0=9D+\sum_j d_j\,\E(v_j^*M_jv_j),
                        \qquad d_j>0,
\]
which is impossible. The last row uses only linear equalities
in the two-copy entries.
\end{proof}

There is also a short argument for the first row. Weights $0,3$
and $2,5$ in the two occupied sectors give $\mu=5/2$ and
probability $1/6$ at weight zero in the first sector. On this
logical two-plane the operator $I-W/3$ restricts the marked
strings to the zero string. Both $I-W/3$ and its product with
any single-qubit operator on the two unused sites are detected.
The conditional matrix at the zero string, multiplied by $\sqrt6$,
would therefore encode a qubit on the two unused sites with either
one erasable. Recovery on the two disjoint qubits would clone the
unknown input, a contradiction~\cite{nocloning}.

\section{The two three-copy certificates}\label{sec:cubic}
The remaining cases are $p=3$ with $m=7$, $b=022$ and $p=4$
with $(r,s)=(4,3)$, $b=013$. Denote an averaged monomial by
\[
 m(x_1,x_2,x_3\,|\,y_1,y_2,y_3)
   =\E[P_{x_1y_1}P_{x_2y_2}P_{x_3y_3}].
\]
We multiply the equalities of Section~\ref{sec:cert} by an
additional entry $P_{rs}$ before averaging. The letters $r,s$
as subscripts in this section denote strings.

\subsection{Order three with a logical two-plane}
For the sector of charge two, each weight-two string $x$ occurs
with its bitwise complement $\bar x$ in the following sense.
If the ones of $x$ are $i,j$, then on weights two and five the
indicator of $\{x,\bar x\}$ is
\begin{equation}\label{eq:indicator}
       \tfrac14\left(1-\tfrac13(z_i+z_j)Z+z_i z_j\right),
       \qquad Z=\sum_{\ell=1}^7 z_\ell,\quad z_\ell=(-1)^{x'_\ell}.
\end{equation}
Here $x'$ is the running string. Indeed $Z=\pm3$, so the
expression is the product of the two indicators
$(1-z_i Z/3)/2$ and $(1-z_j Z/3)/2$ that the indicated positions
are in the minority.

By detection, the two rows $x,\bar x$ of the doublet isometry
therefore form a square matrix $B$ with $B^*B$ scalar. This gives
$BB^*$ equal to the same scalar matrix, including when $B=0$.
The other logical vector vanishes on both strings. In particular,
\begin{equation}\label{eq:doublet}
           P_{xx}=P_{\bar x\bar x},\qquad P_{x\bar x}=0 .
\end{equation}
On $P_2/2$ the weights two and five each have probability $1/2$.
Thus $\mu=7/2$ and $\nu=29/2$. On $P_0$ the weights are $0,3,6$,
so the all-zero string has
\begin{equation}\label{eq:anchor}
          P_{00}=(\nu-9\mu+18)/18=1/18 .
\end{equation}

In addition to the lifted equations we use~\eqref{eq:doublet}
times two entries of $P$, the vanishing $3$ by $3$ minors of
$P_2$, and $(18P_{00}-\tr P_0)$ times two entries. On three copies
let $D_{13}$ act as $\psi\psi^*$ on slots one and three and as $P$
on slot two, with $\psi=\vecop P$. The positive forms use the four
operators
\begin{equation}\label{eq:third}
 P^{\otimes3},\quad
 T=P\otimes P\otimes\overline P,\quad
 D_{13},\quad 2T-D_{13}.
\end{equation}
The last is tested only on vectors with slots one and three in
the coordinate sector of charge two. Positivity on this subspace
follows from the last operator in~\eqref{eq:pairforms}. The
restriction matters. On the full space $\psi/\sqrt3$ in slots one and
three tensored with a unit code vector in slot two would give
expectation $2-3=-1$.

\begin{lemma}\label{lem:third}
The case $p=3$, $m=7$, $b=022$ is impossible.
\end{lemma}
\begin{proof}
The table \texttt{third.json} contains 22,206 equality
multipliers and 385 nonnegative forms. Denote their weighted sums
by $L$ and $F$, respectively. Thus $L=0$ and $F\ge0$.
Adding $10^{15} P_{00}^3$ and collecting coefficients as in
Section~\ref{sec:cert}, the calculation in \texttt{third.py} gives
\begin{equation}\label{eq:lone}
 \E[10^{15}P_{00}^3+L+F]=\sum_\alpha e_\alpha m_\alpha,
 \qquad \sum_\alpha |e_\alpha|=18\,887\,742 .
\end{equation}
The $m_\alpha$ are representatives of the resulting classes of
entries. Every entry of an orthogonal projection is bounded in
modulus by one, so $|m_\alpha|\le1$. By~\eqref{eq:anchor} this
would imply $10^{15}\le 18^3\cdot18\,887\,742$.
The difference of the left and right sides is
$999\,889\,846\,688\,656$.
\end{proof}

\subsection{Order four with three distinct eigenvalues}
For this case label the logical eigenvectors by $0,1,3$. At a
physical string $a$ there is at most one nonzero entry across
the three vectors. Write it as $v_a$, with $v_a=0$ on charge
two. Thus $P_{ad}=v_a\overline{v_d}$ at equal occupied charges,
and $P_{ad}=0$ otherwise.

Average also over the three independent phases of the logical
eigenvectors. On the four quarter-turn sites we may complement
all bits at once, which negates the charge and exchanges the two
one-dimensional sectors $1$ and $3$. On the other three sites
we may complement any even number of bits, which preserves the
charge. Both operations take the same spectral case to itself.
These permutations of the basis and of the logical labels preserve
the phase averages.

The nonnegative tests now have a direct amplitude description.
For each specified list of triples $(a,b,c)$ use either
\[
                    w_{abc}=v_a v_b v_c
        \quad\text{or}\quad
                    w_{abc}=v_a v_b\overline{v_c}.
\]
For every supplied integer vector $u$ the form is
$\abs{\sum_{a,b,c}u_{abc}w_{abc}}^2$. Every term surviving the
logical phase average has equal multisets of charges among the
three unconjugated and three conjugated amplitudes. Pairing them
by charge therefore expresses this term as a product of three
entries of $P$. All such pairings agree by the rank-one property.

Choose one representative entry of $P^{\otimes3}$ for each
surviving class. Different classes use distinct entries, since
a fixed entry has a unique amplitude expansion in the occupied
sectors. Averaging reduces squared norm, giving
\begin{equation}\label{eq:square}
       \sum_\alpha m_\alpha^2
         \le \E\norm{P^{\otimes3}}_{\rm F}^2
         =(\tr P)^3=27 .
\end{equation}
No factor counting the orbit size is needed in this bound.

\begin{lemma}\label{lem:fourth}
The case $p=4$, $(r,s)=(4,3)$, $b=013$ is impossible.
\end{lemma}
\begin{proof}
The 15,719 signed equalities in \texttt{fourth.json}
use~\eqref{eq:main} and the two differences
$\tr((P_c-P_0)E)P=0$ for $c=1,3$, each times a further entry.
The table includes 685 squares in 83 groups, with one list of
triples per group. Write $L,F$ for the sums as before. Starting
with $D(\tr P_0)^3$, where $D=25\,684\,811\,309\,759$,
the expansion in \texttt{fourth.py} yields
\begin{align*}
 \E[D(\tr P_0)^3+L+F]&=\sum_\alpha e_\alpha m_\alpha,\\
 \sum_\alpha e_\alpha^2&=2\,125\,572\,036\,592\,917\,380\,548 .
\end{align*}
The left side of the first equality is at least $D$, since
$\tr P_0=1$. By~\eqref{eq:square} its square is at most
$27\sum_\alpha e_\alpha^2$, whereas
\[
 D^2-27\sum_\alpha e_\alpha^2
       =659\,652\,141\,572\,935\,828\,279\,363\,285>0 .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:orders}]
The two lists~\eqref{eq:three-list} and~\eqref{eq:four-list}
exhaust orders three and four by Section~\ref{sec:cases}.
Lemma~\ref{lem:pairs} excludes nine cases and
Lemmas~\ref{lem:third} and~\ref{lem:fourth} exclude the last two.
Order six would give order three by squaring. The earlier order
bound now gives the result.
\end{proof}

\section{Verification and scope}

The idea behind the computation is to look for separating linear
forms on moments, a method closely related to semidefinite
bounds on quantum codes~\cite{amnh,am}. In the search we removed
linear dependencies, tested positivity on smaller subspaces and
used approximate negative eigendirections to select vectors.
Rounding those vectors changes the inequalities. We therefore
recovered integer multipliers and expanded every expression anew.
The signs in the proofs use only the resulting integers.

The ancillary directory \texttt{anc/checks} in the source bundle contains the three
integer tables as plain JSON files, the order-four screen and the primary
verification programs. From the extracted directory run
\begin{center}
\texttt{python3 -I -B anc/checks/run.py}
\end{center}
with Python 3.11 or later. The computation needs no external
packages. The following details specify the conventions used
in reconstructing the finite sums.
\begin{itemize}
\item In a physical row index the least significant bit is the
first site. Coefficients one come first. A mask $S$ describes
its support by the ones in its binary representation.
The three-copy order-three table instead stores the length of
an initial segment of at most two sites.
\item In the two-copy tables the four types are numbered from zero
in the order of~\eqref{eq:pairforms}. In the order-three cubic
table the four types in~\eqref{eq:third} have labels
$\mathtt{o},\mathtt{t},\mathtt{v},\mathtt{r}$ in that order.
The order-four cubic table uses a bit to indicate conjugation
of the third amplitude.
\item For a product of $d$ entries a site carries the two lists
of $d$ row and column bits. The phase condition retains a site
only if the two lists have equal weight. Permuting sites within
each coefficient class corresponds to sorting these site labels.
Permitted bit flips complement the two lists together.
For the half turns in the order-four cubic case, take the smaller
of each label and its complement and retain the parity of the
number of replacements. This gives exactly the orbits under
permutations and even numbers of flips. Indeed after matching the
smaller labels, two strings of choices differ in an even number of
positions precisely when their parities agree.
\item The cubic programs group the terms under factor permutations
and conjugation. The program
\texttt{anc/audit/expand.cpp} independently constructs classes from the
images of each new monomial. The driver \texttt{anc/audit/direct.py}
compares the signed residuals class by class. The supplementary
documentation describes the data format and the checks of the
case coverage. The second screening program
\texttt{anc/audit/charge\_check.py} enumerates all $28$ and $160$
nonconstant triples with their site counts before reduction at
orders three and four, respectively. It uses the full list of
binary strings and rational stationarity equations to check
both survivor lists.
\end{itemize}

The exclusions are conditional on the proposed product being a
symmetry. No step takes a code of unknown symmetry and replaces
it by a symmetric code. In particular, a three-plane with trivial
transversal group is consistent with Theorem~\ref{thm:orders}.
Deciding whether any such code exists still requires an isometry
meeting all 210 tests or a contradiction for all remaining
subspaces.

\section*{Acknowledgments}
We thank the maintainers of the lists~\cite{zoo,commons}.
The contributions of Qian~\cite{qian} and Zhang and Cui~\cite{zc}
concern common eigenspaces. The proof uses the prior results identified in
Section~1. OpenAI Codex assisted in developing the arguments,
searching for certificates, writing the verification programs
and formal proofs, and preparing the manuscript.

\end{document}